\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Nontrivial type and common fixed points of nonexpansive semigroups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Norm}[1]{\bigl\lVert#1\bigr\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Var}{Var}

\begin{document}
\title[Nontrivial type and common fixed points]{Nontrivial type and common fixed points\\ of nonexpansive semigroups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
The fixed point theorem and the original cube argument come from AI-assisted notes dated December 14, 2026.
The project used OpenAI Codex and Anthropic's Claude, and the notes do not distinguish their contributions.
Claude checked the argument, improved the cube estimates, searched the literature and prepared the first manuscript and partial Lean verification.
Codex reviewed the paper, developed the resampling argument for uniform scales, and revised the text and verification.
The paper has not been independently refereed.}

\begin{abstract}
    Let a discrete left amenable semigroup act by nonexpansive maps on a nonempty weakly compact convex subset $C$ of a real Banach space $X$.
    We prove that if $X$ has nontrivial Rademacher type, then there is a nonexpansive retraction of $C$ onto the set of common fixed points which preserves every closed convex invariant subset of $C$.
    In particular, every Banach space of nontrivial type has the weak fixed point property, and it keeps this property under every equivalent renorming.
    The Radon--Nikodým property is not assumed, and there are dual spaces of type $2$ without it.
    Every nonsingleton minimal closed convex invariant set contains almost isometric copies of all normalized Hamming cubes.
    For each prescribed distortion greater than one, every sufficiently small positive scale works simultaneously for all dimensions, all finite intersections of images of the set and all weak neighborhoods of a single Chebyshev center.
    The proof replaces an invariant mean on words of averaged maps by finitely supported independent parameters.
    Changing one parameter has little effect, yet two independent samples stay far apart on average.
    This contradicts nontrivial Enflo type.
    Resampling a fraction of the parameters gives the uniform choice of scale.
\end{abstract}

\subjclass[2020]{Primary 47H10; Secondary 46B20, 43A07, 47H09, 47H20}
\keywords{nonexpansive map, common fixed point, amenable semigroup, Rademacher type, Enflo type, Hamming cube, weak fixed point property}
\maketitle

\section{Introduction}

Let $C$ be a nonempty weakly compact convex subset of a real Banach space $X$, and let $S$ be a semigroup.
An \emph{action} of $S$ on $C$ is a family of maps $T_s\colon C\to C$, $s\in S$, with $T_sT_t=T_{st}$, and it is \emph{nonexpansive} if $\norm{T_sy-T_sz}\le\norm{y-z}$ for all $s\in S$ and $y,z\in C$.
We put $\Fix S=\{y\in C:T_sy=y\text{ for all }s\in S\}$ and call $M\subseteq C$ \emph{invariant} if $T_sM\subseteq M$ for all $s\in S$.
We regard $S$ as discrete and call it \emph{left amenable} if there is a positive linear functional $m$ on $\ell^\infty(S)$ with $m(1)=1$ and $m_s(f(ts))=m_s(f(s))$ for all $t\in S$ and $f\in\ell^\infty(S)$.
We write the variable over which a mean is taken as an index.
All commutative semigroups and all amenable groups are left amenable.

A single nonexpansive map of $C$ can be free of fixed points, by Alspach's example in $L_1$ \cite{Alspach1981}.
Which geometric properties of $X$ exclude this, for one map or for a semigroup, is an old question.
For commuting maps Bruck assumed the fixed point and conditional fixed point properties of $C$.
He asked whether one could replace commutativity by left reversibility, which means that any two right ideals intersect \cite[Theorem~1 and Remark~3]{Bruck1974}.
Lau pointed out that the question was open even for left amenable semigroups \cite[Open Problem~2]{Lau2010}.
Recent work treats reflexive spaces for a single map \cite{OpenAI2026} and left reversible semigroups \cite{Goel2026}.
The Radon--Nikodým property (RNP) also suffices \cite{ExactRNP2026,Goel2026,BorzRNP2026}.
The paper \cite{BorzRNP2026} further treats spaces of Szlenk index at most $\omega$ and a more general condition on trees in weakly compact sets.

Here we use a different property.
A Banach space $X$ has \emph{Rademacher type} $p\in[1,2]$ if there is $\tau$ such that
$$
    \E\Norm{\sum_{j=1}^n\eps_jx_j}^p\le\tau^p\sum_{j=1}^n\norm{x_j}^p
$$
for all $n$ and $x_1,\dots,x_n\in X$, where $\eps_j$ are independent uniform signs.
The type is \emph{nontrivial} if $p>1$.
A metric space $(M,d)$ has \emph{Enflo type} $p$ if there is $A$ such that for all $n$ and $f\colon\{0,1\}^n\to M$
\begin{equation}\label{eq:enflo}
    \E d(f(v),f(\bar v))^p\le A^p\sum_{j=1}^n\E d(f(v),f(v^{(j)}))^p,
\end{equation}
where $v$ is uniform in $\{0,1\}^n$, the vertex $\bar v$ is antipodal to $v$, and $v^{(j)}$ differs from $v$ exactly in the $j$th coordinate.
By a theorem of Ivanisvili, van Handel and Volberg \cite[Theorem~1.1]{IvHaVo2020}, a Banach space of Rademacher type $p$ has Enflo type $p$.
Enflo type clearly passes to subsets.

\begin{theorem}\label{thm:main}
    Let a discrete left amenable semigroup $S$ act nonexpansively on a nonempty weakly compact convex subset $C$ of a real Banach space $X$.
    Suppose that $X$ has nontrivial Rademacher type or, more generally, that for some $a\in S$ the set $T_aC$ has Enflo type $p$ for some $p>1$.
    Then $\Fix S$ is nonempty and there is a nonexpansive retraction of $C$ onto $\Fix S$ which maps every closed convex invariant subset of $C$ into itself.
    In particular, every nonempty closed convex invariant subset of $C$ contains a common fixed point.
\end{theorem}

No continuity of the action in the weak topology is assumed.
For the additive semigroup of positive integers we obtain a statement about single maps.
Recall that $X$ has the \emph{weak fixed point property} if every nonexpansive self-map of a nonempty weakly compact convex subset of $X$ has a fixed point.

\begin{corollary}\label{cor:wfpp}
    Every real Banach space isomorphic to a space of nontrivial Rademacher type has the weak fixed point property.
\end{corollary}

Indeed, type is an isomorphic invariant.
The RNP and nontrivial type are independent.
Section~\ref{sec:scope} gives a dual space of type $2$ without the RNP and a reflexive space of trivial type.
The results for the RNP also cover left reversible semigroups without a left invariant mean.

Theorem~\ref{thm:main} is a consequence of a description of possible counterexamples.
A nonempty closed convex invariant subset $K$ of $C$ is \emph{minimal} if it contains no smaller set of this kind.
Its \emph{Chebyshev radius} is $r=\min_{x\in K}\sup_{y\in K}\norm{x-y}$, and $x\in K$ is a \emph{center} if the minimum is attained at $x$.
For $u,v\in\{0,1\}^k$ let $d_k(u,v)$ be the number of coordinates in which $u$ and $v$ differ, divided by $k$.

We say that a map $v\mapsto y_v$ realizes a metric $d$ at scale $s>0$ with distortion at most $D$ if
\begin{equation}\label{eq:scale}
    s\,d(u,v)\le\norm{y_u-y_v}\le Ds\,d(u,v)\qquad\text{for all }u,v.
\end{equation}
For a nonempty finite set $A\subseteq S$ write $K_A=\bigcap_{a\in A}T_aK$.

\begin{theorem}\label{thm:cubes}
    Let a discrete left amenable semigroup $S$ act nonexpansively on a minimal weakly compact convex set $K$ of Chebyshev radius $r>0$.
    There is a center $p$ of $K$ with the following properties.
    \begin{enumerate}
        \item[(i)] For every $\eps>0$ there is $s_0>0$ such that for every $0<s\le s_0$, every nonempty finite $A\subseteq S$, every weak neighborhood $O$ of $p$ and every $k\ge1$, the set $K_A\cap O$ contains a realization of $d_k$ at scale $s$ with distortion at most $1+\eps$.
        \item[(ii)] For $0<\eps<2/3$ and all $A,O,k$ as in (i), one can also find points $y_v\in K_A\cap O$, $v\in\{0,1\}^k$, with
        \begin{equation}\label{eq:cubes}
            \Bigl(\frac23-\eps\Bigr)r\,d_k(u,v)\le\norm{y_u-y_v}\le(2+\eps)r\,d_k(u,v).
        \end{equation}
    \end{enumerate}
    In either assertion, given a finite set $Q\subseteq K$ and $\rho>0$, one may require in addition that
    \begin{equation}\label{eq:sphere}
        \bigl|\norm{y_v-q}-r\bigr|<\rho\qquad(v\in\{0,1\}^k,\ q\in Q).
    \end{equation}
\end{theorem}

Part (i) allows $s_0$ to depend on the action and on $\eps$.
Part (ii) gives a separate estimate in terms of the radius, with distortion arbitrarily close to $3$.
In particular, one may take $Q=\{p\}$ and place all the vertices arbitrarily close to the sphere of radius $r$ about $p$.
The criterion of Li \cite[Theorem~1]{Li2026Enflo} already gives almost isometric cubes in a metric space without nontrivial Enflo type.
There the scale may depend on the dimension.
Here the same interval of scales works even as $O$ shrinks and $A$ grows.

\begin{corollary}\label{cor:local}
    Let $S$ and $C$ be as in Theorem~\ref{thm:main}, without the assumption on type.
    Suppose that for each $q\in C$ there is $\eps>0$ such that for arbitrarily small $s>0$ one can find a weak neighborhood $O$ of $q$, a nonempty finite $A\subseteq S$ and $k\ge1$ for which
    $$
        O\cap\bigcap_{a\in A}T_aC
    $$
    contains no realization of $d_k$ at scale $s$ with distortion at most $1+\eps$.
    Then the conclusion of Theorem~\ref{thm:main} holds.
\end{corollary}

For instance, it suffices that for each $q$ there exist $a$, a weak neighborhood $O_q$ and a dimension $k$ such that $T_aC\cap O_q$ contains no copy of $d_k$ with distortion at most $5$ at any scale.
The presence of cubes does not by itself lead to fixed point free maps.
The unit ball of the reflexive space $(\bigoplus_n\ell_1^n)_{\ell_2}$ contains isometric copies of all $(\{0,1\}^k,d_k)$, and yet the conclusion of Theorem~\ref{thm:main} holds there by the results for the RNP.

The idea of the proof is as follows.
Let $x$ be a center of a minimal set $K$ with $r>0$.
We apply to $x$ a word $T_{s_1}H_nT_{s_2}H_{n-1}\cdots T_{s_n}H_1$, where $H_j$ is the homothety with center $x$ and ratio $1-1/j$.
If the letters are averaged by an invariant mean, then the mean distance of the resulting point from every $q\in K$ equals $r$.
An exchange of two neighboring letters by two letters with the same product moves the point by at most $2r/n$.
The main step, Lemma~\ref{lem:finite}, replaces the invariant mean by $n$ independent parameters with finitely many values.
The influence bound survives and the mean distance is at least $r-\eta$ uniformly in $q\in K$.
We may therefore substitute an independent copy of the random point for $q$, and \eqref{eq:enflo} gives a contradiction for large $n$.
For the cubes we study the expected distance moved upon resampling each parameter independently with probability $t$.
A limiting function of $t$ has a positive right derivative at zero, which determines the small scales in Theorem~\ref{thm:cubes}.

The accompanying Lean file checks the word estimates of Lemma~\ref{lem:words} and scalar inequalities used in Section~\ref{sec:cubes}.
The probabilistic arguments, the fixed point and embedding theorems and the cited results are outside this verification.

\section{Words of averaged maps}\label{sec:words}

Throughout Sections~\ref{sec:words}--\ref{sec:cubes}, $S$ is left amenable with a left invariant mean $m$, and $K$ is a minimal weakly compact convex set for a nonexpansive action $(T_s)_{s\in S}$, with Chebyshev radius $r>0$.
The minimum defining $r$ is attained, since $x\mapsto\sup_{y\in K}\norm{x-y}$ is weakly lower semicontinuous, and the set of centers is weakly closed.
The diameter of $K$ is at most $2r$.

A \emph{state} on a set $A$ is a positive linear functional $L$ on $\ell^\infty(A)$ with $L(1)=1$.
If $F\colon A\to K$ is any map, then there is a unique point $b\in K$ with $h(b)=L_\alpha(h(F(\alpha)))$ for all $h\in X^*$, the \emph{barycenter} of $F$ under $L$.
Its existence follows from weak compactness, because for finitely many functionals $h_1,\dots,h_l$ the point $(L_\alpha h_i(F(\alpha)))_{i\le l}$ belongs to the compact convex set $\{(h_i(y))_{i\le l}:y\in K\}$ by separation.
We have
\begin{equation}\label{eq:bary}
    \norm{b-q}\le L_\alpha\norm{F(\alpha)-q}\qquad(q\in X).
\end{equation}

\begin{lemma}\label{lem:radius}
    Let $L$ be a state on $K$ with $L(f\circ T_s)=L(f)$ for all $s\in S$ and $f\in\ell^\infty(K)$.
    Then $L_y\norm{y-q}=r$ for every $q\in K$, and the barycenter of $L$ is a center of $K$.
\end{lemma}

\begin{proof}
    The function $\varphi(q)=L_y\norm{y-q}$ is convex and $1$-Lipschitz on $K$, and
    $$
        \varphi(T_sq)=L_y\norm{T_sy-T_sq}\le\varphi(q).
    $$
    Its nonempty sublevel sets are therefore closed, convex and invariant.
    By minimality $\varphi$ is constant.
    Its value at a center is at most $r$.
    By \eqref{eq:bary}, the barycenter $b$ satisfies $\norm{b-q}\le\varphi(q)$ for all $q\in K$, so the constant is at least $\sup_{q\in K}\norm{b-q}\ge r$.
    Hence it equals $r$, and $b$ is a center.
\end{proof}

Fix a center $x$ of $K$ and $n\ge1$.
For $1\le j\le n$ put
$$
    H_j(y)=\frac1jx+\frac{j-1}jy,
$$
and for a word $w=(s_1,\dots,s_n)\in S^n$ let
$$
    P_w=T_{s_1}H_nT_{s_2}H_{n-1}\cdots T_{s_n}H_1(x)\in K.
$$

\begin{lemma}\label{lem:words}
    Let $w=(s_1,\dots,s_n)\in S^n$.
    \begin{enumerate}
        \item[(i)] $P_{(ts_1,s_2,\dots,s_n)}=T_tP_w$ for $t\in S$.
        \item[(ii)] If $w'$ arises from $w$ by replacing two neighboring letters $s_i,s_{i+1}$ by $s_i',s_{i+1}'$ with $s_i's_{i+1}'=s_is_{i+1}$, then $\norm{P_w-P_{w'}}\le2r/n$.
        \item[(iii)] If $w'$ arises from $w$ by replacing the last letter, then $\norm{P_w-P_{w'}}\le2r/n$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Part (i) is clear.
    For the other parts note that $H_j$ has Lipschitz constant $(j-1)/j$.
    Therefore, for $1\le i\le n$ and $l=n-i+1$, the map $T_{s_1}H_nT_{s_2}H_{n-1}\cdots H_{l+1}T_{s_i}$, which ends with the letter $s_i$, has Lipschitz constant at most
    \begin{equation}\label{eq:prefix}
        \prod_{j=l+1}^n\frac{j-1}j=\frac ln .
    \end{equation}

    In (ii) the map $H_l$ with $l=n-i+1\ge2$ stands between the two letters.
    Let $z\in K$ be the common input to the $(i+1)$st letter of the two words.
    As $x$ is a center,
    $$
        \Norm{H_l(T_{s_{i+1}}z)-T_{s_{i+1}}z}=\frac1l\norm{x-T_{s_{i+1}}z}\le\frac rl .
    $$
    By \eqref{eq:prefix}, deleting $H_l$ from the composition moves $P_w$ by at most $(l/n)(r/l)=r/n$.
    After the deletion the letters enter only through $T_{s_i}T_{s_{i+1}}=T_{s_is_{i+1}}$, and the same holds for $w'$.
    The resulting points coincide, which gives (ii).

    In (iii) the last letter acts on $H_1(x)=x$.
    The two images of $x$ are at distance at most $2r$, and the maps applied after the last letter have together Lipschitz constant at most $\prod_{j=2}^n(j-1)/j=1/n$.
\end{proof}

Let $M_n$ be the state $f\mapsto m_{s_1}\cdots m_{s_n}f(s_1,\dots,s_n)$ on $S^n$, with the mean over $s_n$ taken first.
By Lemma~\ref{lem:words}(i) and left invariance in $s_1$, the state $f\mapsto M_n(f(P_w))$ on $K$ satisfies the assumption of Lemma~\ref{lem:radius}.
Hence the barycenter $b_n$ of $w\mapsto P_w$ under $M_n$ is a center of $K$, and
\begin{equation}\label{eq:flat}
    M_n\norm{P_w-q}=r\qquad(q\in K).
\end{equation}
The point $b_n$ depends on $x$, $n$ and $m$ only.

\section{Finitely many independent parameters}\label{sec:finite}

Flat distance profiles on minimal sets also arise from ultrafilters for left reversible semigroups \cite[Section~3]{BorzRNP2026}.
Here we use left invariance to obtain a finite product measure with small coordinate influences.
This requires a separate argument since an iterated mean need only be finitely additive.
For a map $Y$ defined on a product $A_1\times\dots\times A_n$ we call the supremum of $\norm{Y(\alpha)-Y(\beta)}$ over all $\alpha,\beta$ which differ only in the $j$th coordinate the \emph{influence} of the $j$th parameter.

\begin{lemma}\label{lem:finite}
    Let $a\in S$, $n\ge1$, $\eta>0$ and let $Q\subseteq K$ be finite, possibly empty.
    There are independent random variables $U_1,\dots,U_n$ with finite supports in $S$ and a function $Y=Y(U_1,\dots,U_n)$ with values in $T_aK$ such that every parameter has influence at most $2r/n$ and
    \begin{equation}\label{eq:finite}
        \inf_{q\in K}\E\norm{Y-q}\ge r-\eta,\qquad \norm{\E Y-b_n}\le\eta.
    \end{equation}
    Moreover, $\bigl|\E\norm{Y-z}-r\bigr|\le\eta$ for each $z\in Q$.
\end{lemma}

The first part of the proof is a standard minimax argument.

\begin{lemma}\label{lem:minimax}
    Let $D$ be a nonempty compact convex subset of a Hausdorff topological vector space, let $g_u\colon D\to\R$, $u\in A$, be convex and lower semicontinuous, and suppose that $\sup_{u\in A}g_u(z)>\alpha$ for every $z\in D$.
    Then some convex combination of finitely many of the functions $g_u$ is greater than $\alpha$ on $D$.
\end{lemma}

\begin{proof}
    By compactness the open sets $\{g_u>\alpha\}$ with $u$ in some finite set $\{u_1,\dots,u_l\}$ cover $D$.
    The set
    $$
        V=\{t\in\R^l:\text{there is }z\in D\text{ with }g_{u_i}(z)\le t_i\text{ for all }i\}
    $$
    is convex, closed by compactness of $D$, and contains $t+t'$ for $t\in V$ and $t'\in[0,\infty)^l$.
    It does not contain $(\alpha,\dots,\alpha)$.
    Strict separation gives $c\in\R^l$ with $\inf_{t\in V}\sum_ic_it_i>\alpha\sum_ic_i$.
    The coefficients $c_i$ are nonnegative, since the infimum is finite, and they are not all zero.
    Dividing by their sum, we obtain the weights.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:finite}]
    For $u\in S$ we have $m(1_{uS})=1$, since $1_{uS}(us)=1$ for all $s\in S$.
    Finite intersections of the sets $uS$ therefore have mean one and are nonempty.
    So for every finite $A\subset S$ there are $d\in S$ and a map $c\colon A\to S$ with $u\,c(u)=d$ for all $u\in A$.

    \emph{The words.}
    We will choose independent variables $U_1,\dots,U_n$ with finite supports, in this order.
    Once the support of $U_j$ with $j<n$ is chosen, we fix $d_j$ and $c_j$ as above for this support.
    Put
    $$
        W=\bigl(U_1,\,c_1(U_1)U_2,\,c_2(U_2)U_3,\,\dots,\,c_{n-1}(U_{n-1})U_n\bigr)
    $$
    and $Y=P_W$.
    Changing $U_j$ with $j<n$ affects only the $j$th and $(j+1)$st letter, and their product is $U_1c_1(U_1)U_2=d_1U_2$ for $j=1$ and
    $$
        c_{j-1}(U_{j-1})U_j\,c_j(U_j)U_{j+1}=c_{j-1}(U_{j-1})\,d_j\,U_{j+1}
    $$
    for $j>1$, which does not depend on $U_j$.
    Changing $U_n$ affects only the last letter.
    Lemma~\ref{lem:words} bounds all influences by $2r/n$.
    If $U_1$ has values in $aS$, then $Y\in T_aK$.

    \emph{The functions.}
    Give $K$ its weak topology and the closed unit ball $B^*$ of $X^*$ its weak* topology.
    The product $D=K\times B^*\times[-1,1]^Q$ is compact and convex.
    For $\xi=(q,h,\lambda)\in D$ put
    $$
        V_n(w;\xi)=\norm{P_w-q}+h(P_w-b_n)
          +\sum_{z\in Q}\lambda_z\bigl(\norm{P_w-z}-r\bigr),
    $$
    and define $V_{j-1}(\sigma;\xi)=m_sV_j((\sigma,s);\xi)$ for $\sigma\in S^{j-1}$ and $j=n,\dots,1$.
    By \eqref{eq:flat} and the definition of $b_n$ we have $V_0=r$ on $D$.
    For fixed $\sigma\in S^j$ the function $V_j(\sigma;\cdot)$ is a sum of a convex $1$-Lipschitz function of $q$, a linear function of $\lambda$ and $h(b_\sigma-b_n)$, where $b_\sigma\in K$ is the barycenter over the remaining letters.
    Since norm-continuous convex functions are weakly lower semicontinuous, $V_j(\sigma;\cdot)$ is convex and lower semicontinuous on $D$.
    Neither weak continuity of the maps $T_s$ nor an exchange of a limit with the mean is needed here.

    \emph{The distributions.}
    Let $W_j$ denote the word formed by the first $j$ letters of $W$, which depends on $U_1,\dots,U_j$.
    We show by induction that $U_1,\dots,U_j$ can be chosen so that
    \begin{equation}\label{eq:step}
        A_j(\xi):=\E V_j(W_j;\xi)>r-\frac{j\eta}n\qquad(\xi\in D),
    \end{equation}
    where for $j=0$ we start with $A_0=r$.
    Let $1\le j\le n$ and suppose that the first $j-1$ variables have been chosen.
    For $u\in S$ put
    $$
        g_u(\xi)=\E V_j\bigl((W_{j-1},c_{j-1}(U_{j-1})u);\xi\bigr),
    $$
    where the factor $c_{j-1}(U_{j-1})$ is omitted if $j=1$.
    The expectation is a finite sum, so left invariance of $m$ gives $m_u(g_u(\xi))=A_{j-1}(\xi)$.
    For $j=1$ this mean does not change if we restrict $u$ to $aS$, since $m(1_{aS})=1$.
    Hence for every $\xi\in D$ the supremum of $g_u(\xi)$ over $u\in S$, or over $u\in aS$ if $j=1$, is at least $A_{j-1}(\xi)>r-j\eta/n$.
    For $j=1$ the last inequality holds since $A_0=r$.
    Lemma~\ref{lem:minimax} with $\alpha=r-j\eta/n$ gives a finitely supported distribution, which we take for $U_j$, independent of $U_1,\dots,U_{j-1}$.
    Then $A_j(\xi)=\E g_{U_j}(\xi)>r-j\eta/n$ on $D$.

    Taking $j=n$, $h=0$ and $\lambda=0$ gives the lower bound in \eqref{eq:finite}.
    To get the other estimates set $q=x$, so that $\norm{Y-x}\le r$.
    Taking the infimum over $h$ and the signs of the $\lambda_z$ in \eqref{eq:step} gives
    $$
        \norm{\E Y-b_n}+\sum_{z\in Q}\bigl|\E\norm{Y-z}-r\bigr|\le\eta .
    $$
\end{proof}

The distribution of $U_j$ does not depend on the values of the previous variables.
This is what makes the parameters independent, and it is the reason for applying Lemma~\ref{lem:minimax} to averages over all beginnings of the word.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

\begin{proposition}\label{prop:singleton}
    For no $a\in S$ and $p>1$ does the set $T_aK$ have Enflo type $p$.
\end{proposition}

\begin{proof}
    Suppose that $T_aK$ has Enflo type $p>1$, and let $A$ be a constant in \eqref{eq:enflo}.
    Take $Y$ from Lemma~\ref{lem:finite} with $Q=\varnothing$ and $0<\eta<r$, and let $U^0=(U^0_j)_{j\le n}$ and $U^1=(U^1_j)_{j\le n}$ be independent copies of $(U_j)_{j\le n}$.
    For $v\in\{0,1\}^n$ put $f(v)=Y(U_1^{v_1},\dots,U_n^{v_n})\in T_aK$.
    The points $f(v)$ and $f(v^{(j)})$ are at distance at most $2r/n$ for every choice of the parameters.
    For each fixed $v$ the points $f(v)$ and $f(\bar v)$ are independent with the distribution of $Y$.
    By the first part of \eqref{eq:finite}, applied to the values of $f(\bar v)$ in place of $q$,
    $$
        r-\eta\le\E\norm{f(v)-f(\bar v)}\le\bigl(\E\norm{f(v)-f(\bar v)}^p\bigr)^{1/p}.
    $$
    We average the $p$th powers over $v$ and use \eqref{eq:enflo} for each choice of the parameters.
    Then
    $$
        r-\eta\le A\Bigl(n\Bigl(\frac{2r}n\Bigr)^p\Bigr)^{1/p}=2Ar\,n^{-(p-1)/p},
    $$
    for every $0<\eta<r$.
    Letting $\eta$ decrease to zero gives $n^{1-1/p}\le2A$ for every $n$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
    By \cite[Theorem~1.1]{IvHaVo2020} we may assume that $T_aC$ has Enflo type $p>1$.
    Every nonempty closed convex invariant $M\subseteq C$ contains a minimal set $K$ by weak compactness and Zorn's lemma.
    Since $T_aK\subseteq T_aC$, Proposition~\ref{prop:singleton} shows that the Chebyshev radius of $K$ is zero.
    So $K$ is a single point, and it belongs to $\Fix S$.
    It remains to construct the retraction, and for this we follow Bruck \cite[p.~66]{Bruck1974}.

    Let $\mathcal P$ be the set of all nonexpansive maps $P\colon C\to C$ which fix every point of $\Fix S$ and map every closed convex invariant subset of $C$ into itself.
    It is convex, closed under composition and contains all $T_s$.
    It is also compact in the topology of pointwise weak convergence, because it is closed in $C^C$ by weak lower semicontinuity of the norm and weak closedness of closed convex sets.
    Order the functions $d_P(y,z)=\norm{Py-Pz}$, $P\in\mathcal P$, pointwise.
    For any chain the sets $\{Q\in\mathcal P:d_Q\le d_P\}$ indexed by its members are nested, nonempty and closed.
    Compactness gives a lower bound for the chain, so Zorn's lemma gives $P\in\mathcal P$ with $d_P$ minimal.
    Fix $z\in C$.
    The set $\{Q(Pz):Q\in\mathcal P\}$ is nonempty, convex, weakly compact and invariant.
    Hence it contains a common fixed point $q=Q(Pz)$ with $Q\in\mathcal P$.
    Since $QP\in\mathcal P$ and $\norm{QPy-QPy'}\le\norm{Py-Py'}$ for all $y,y'\in C$, minimality gives equality.
    For the points $z$ and $q$ we get
    $$
        \norm{Pz-q}=\norm{Pz-Pq}=\norm{QPz-QPq}=\norm{q-q}=0.
    $$
    Therefore $Pz\in\Fix S$ for every $z\in C$, and $P$ is the required retraction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:wfpp}]
    Let $T$ be a nonexpansive self-map of a nonempty weakly compact convex set $C$ in a space isomorphic to a space of type $p>1$.
    This space also has type $p$.
    The commutative semigroup $\{1,2,\dots\}$ with addition is left amenable and acts on $C$ by the powers of $T$, and its common fixed points are the fixed points of $T$.
\end{proof}

\begin{remark}\label{rem:twosided}
    Suppose that $S$ also has a right invariant mean $m'$, for example that $S$ is an amenable group.
    Then in Theorem~\ref{thm:main} there is a retraction $Q$ with the same properties and $T_sQ=QT_s=Q$ for all $s\in S$.
    To see this, let $Rz$ be the barycenter of $s\mapsto T_sz$ under $m'$.
    For $\norm h\le1$ we have $h(Ry-Rz)=m'_s h(T_sy-T_sz)\le\norm{y-z}$, so $R$ is nonexpansive.
    It preserves all closed convex invariant sets by the barycenter construction, fixes $\Fix S$, and satisfies $RT_s=R$ by right invariance.
    For the retraction $P$ of Theorem~\ref{thm:main} the map $Q=PR$ is as required.
\end{remark}

\section{Hamming cubes in minimal sets}\label{sec:cubes}

Choose a weak cluster point $p$ of $(b_n)$ in $K$, so that every weak neighborhood of $p$ contains $b_n$ for arbitrarily large $n$.
The set of centers is weakly closed, hence $p$ is a center.
We first construct a single function on $[0,1]$ which will describe the distances in all the finite configurations.

\subsection*{Resampling}
For $Y=Y(U)$ as in Lemma~\ref{lem:finite}, let $U^t$ be obtained from $U$ by replacing each $U_i$ with an independent copy with probability $t$, independently across coordinates.
Put
$$
    \phi_Y(t)=\E\norm{Y(U)-Y(U^t)}\qquad(0\le t\le1).
$$
We have $\phi_Y(0)=0$ and $\phi_Y(1)\ge r-\eta$ by independence and \eqref{eq:finite}.
Since the expected number of replacements is $nt$, we have $\phi_Y(t)\le 2rt$.

Give the coordinates independent uniform marks in $[0,1]$, independent of $U$.
For any fixed interval of length $t$, replace all coordinates marked in it by fresh independent copies.
We can repeat this operation for a list of intervals, keeping the marks.
Conditional on the marks, the vector before each step still has the product law of $U$.
Thus the unconditional expected distance moved by $Y$ at a step of length $t$ is $\phi_Y(t)$.
With two disjoint intervals of lengths $s,t$ the total effect has the law of resampling with probability $s+t$.
The triangle inequality in both directions gives
\begin{equation}\label{eq:sub}
    \abs{\phi_Y(s+t)-\phi_Y(s)}\le \phi_Y(t)\le 2rt\qquad(s,t\ge0,\ s+t\le1).
\end{equation}
For $t>0$ cover $[0,1]$ by $\lceil 1/t\rceil$ intervals of length $t$, allowing overlaps.
Every coordinate is renewed at least once, so the final vector is independent of the initial one, even conditionally on the marks.
Consequently
\begin{equation}\label{eq:cover}
    \phi_Y(1)\le\lceil 1/t\rceil\,\phi_Y(t).
\end{equation}

By the Arzelà--Ascoli theorem the nonnegative $2r$-Lipschitz functions on $[0,1]$ vanishing at zero form a compact set in the uniform norm.
For nonempty finite $A\subseteq S$, finite $Q\subseteq K$, a weak neighborhood $V$ of $p$ and $N\ge1$, take the closure of the family obtained with
$$
    n\ge N,\qquad b_n\in V,\qquad \eta=r/n,\qquad Y\text{ taking values in }K_A,
$$
and with the estimates of Lemma~\ref{lem:finite} for $Q$.
This family is nonempty.
Indeed, choose $n$ first, then take $a\in\bigcap_{u\in A}uS$ as in the proof of that lemma and use $T_aK\subseteq K_A$.
These closed sets have the finite intersection property by taking unions of the finite sets, intersections of neighborhoods and the largest lower bound on $n$.
Fix a function $\Phi$ in their intersection.
It satisfies \eqref{eq:sub} and \eqref{eq:cover} in place of $\phi_Y$, and $\Phi(1)\ge r$.

\subsection*{Realizing the distances}
Let $(F,d)$ be a finite metric space for which there is a random partition $\Pi$ of $F$ with
\begin{equation}\label{eq:part}
    d(u,v)=\mathbb P\{u,v\text{ belong to different blocks of }\Pi\}.
\end{equation}
For $d_k$ we simply partition the vertices according to their bit in one uniformly chosen coordinate.
More generally, one may use arbitrary finite alphabets and choose the coordinate with prescribed weights of sum one.

\begin{lemma}\label{lem:realize}
    For every $0<\theta\le1$, every $(F,d)$ as in \eqref{eq:part} and every $A,O,Q,\rho$ as in Theorem~\ref{thm:cubes}, there are points $y_v\in K_A\cap O$, $v\in F$, satisfying \eqref{eq:sphere} with $F$ in place of the cube and
    $$
        \bigl|\norm{y_u-y_v}-\Phi(\theta d(u,v))\bigr|<\rho\qquad(u,v\in F).
    $$
\end{lemma}

\begin{proof}
    We may take $O$ to be given by $\abs{h_j(y-p)}<\delta$, $1\le j\le l$, with $\norm{h_j}\le1$ and $\delta>0$.
    Use the neighborhood $V$ given by the same inequalities with $\delta/3$.
    By the choice of $\Phi$ we may take $Y$ as above for $A,Q,V$ with arbitrarily large $n$ and $\norm{\phi_Y-\Phi}_\infty<\rho/3$.

    For each $i\le n$ take the one-block partition of $F$ with probability $1-\theta$ and a copy of $\Pi$ otherwise.
    Assign independent copies of $U_i$ to its blocks.
    Make all these choices independently for different $i$.
    For $v\in F$ let $U_i(v)$ be the value assigned to its block and put $y_v=Y(U_1(v),\dots,U_n(v))$.
    Each $y_v$ has the law of $Y$.
    At coordinate $i$ the inputs for $u,v$ share a sample unless their blocks differ, in which case they use independent samples.
    Thus
    $$
        \E\norm{y_u-y_v}=\phi_Y(\theta d(u,v)).
    $$

    A real function of independent finite random variables with coordinate oscillations at most $\beta_i$ has variance at most $\sum_i\beta_i^2/4$.
    Indeed, reveal the variables successively and take the martingale of conditional expectations.
    Given the past, the next conditional expectation ranges over an interval of length at most $\beta_i$, so its conditional variance is at most $\beta_i^2/4$ by comparison with the midpoint.
    The martingale differences are orthogonal.

    Changing the partition and all its samples at one coordinate moves each $y_v$ by at most $2r/n$.
    Hence
    $$
        \Var\norm{y_u-y_v}\le4r^2/n,\qquad
        \Var h_j(y_v)\le r^2/n,\qquad
        \Var\norm{y_v-q}\le r^2/n.
    $$
    By Lemma~\ref{lem:finite}, the last two means differ from $h_j(b_n)$ and $r$, respectively, by at most $r/n$ for $q\in Q$.
    The number of constraints is independent of $n$.
    Take $n$ so large that $r/n<\min(\rho,\delta)/3$ and, by Chebyshev's inequality and the union bound, with positive probability all quantities deviate from their means by less than $\min(\rho,\delta)/3$.
    Any such outcome works.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubes}]
    We prove both assertions for every metric satisfying \eqref{eq:part}.
    For a singleton the conclusion follows directly from Lemma~\ref{lem:realize}.
    Assume $\abs F\ge2$ and put $b=\min_{u\ne v}d(u,v)>0$.

    For (i) we use the slope at zero.
    Put $L=\sup_{0<t\le1}\Phi(t)/t$, so $r\le L\le 2r$.
    For $0<t<h\le1$ write $h=mt+w$ with $m=\lfloor h/t\rfloor$ and $0\le w<t$.
    By subadditivity in \eqref{eq:sub},
    $$
        \Phi(h)\le m\Phi(t)+\Phi(w)\le(h/t)\Phi(t)+2rt .
    $$
    Thus $\liminf_{t\downarrow0}\Phi(t)/t\ge\Phi(h)/h$ for every $h\in(0,1]$, and
    $$
        \lim_{t\downarrow0}\Phi(t)/t=L .
    $$
    Choose $0<\alpha<1/2$ with $(1+\alpha)/(1-2\alpha)\le1+\eps$.
    There is $\theta_0\in(0,1]$ such that $\Phi(t)\ge(1-\alpha)Lt$ for $0<t\le\theta_0$.
    Set $s_0=(1-2\alpha)L\theta_0$.
    For $0<s\le s_0$ apply Lemma~\ref{lem:realize} with parameter $\theta$ and tolerance $\rho'$ given by
    $$
        \theta=\frac{s}{(1-2\alpha)L},\qquad \rho'=\min\{\rho,\alpha L\theta b\}.
    $$
    Since $d(u,v)\le1$, we obtain
    $$
        (1-2\alpha)L\theta\,d(u,v)\le\norm{y_u-y_v}
        \le(1+\alpha)L\theta\,d(u,v).
    $$
    This is \eqref{eq:scale} with $D=1+\eps$.

    For (ii) we claim that
    \begin{equation}\label{eq:full}
        \tfrac23 rt\le\Phi(t)\le 2rt\qquad(0\le t\le1).
    \end{equation}
    The upper bound follows from \eqref{eq:sub}.
    For $0<t\le1/2$, \eqref{eq:cover} gives $r\le\lceil1/t\rceil\Phi(t)$ and $\lceil1/t\rceil\le(1+t)/t\le3/(2t)$.
    For $1/2\le t\le3/4$, two intervals suffice, so $\Phi(t)\ge r/2\ge 2rt/3$.
    Finally for $3/4\le t\le1$, the Lipschitz bound gives $\Phi(t)\ge r-2r(1-t)\ge 2rt/3$.
    Lemma~\ref{lem:realize} with $\theta=1$ and tolerance $\min\{\rho,\eps rb\}$ now gives \eqref{eq:cubes}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:local}]
    If a minimal set $K\subseteq C$ had more than one point, take the center $p$ of Theorem~\ref{thm:cubes} and the $\eps$ in the hypothesis at $q=p$.
    Choose one of the excluded scales $s$ with $s\le s_0$.
    Part (i) gives a realization for precisely the corresponding $A,O,k$, a contradiction.
    All minimal sets are therefore singletons and the proof of Theorem~\ref{thm:main} supplies the retraction.
\end{proof}

\begin{remark}\label{rem:sharp}
    For $A,O$ as in Theorem~\ref{thm:cubes}, fix $n\ge1$ and $p>1$.
    The least constant in \eqref{eq:enflo} for this $n$ and maps into $K_A\cap O$ is exactly $n^{1-1/p}$.
    Indeed, for a realization of $d_n$ as in (i) every diagonal has length at least $s$ and every edge has length at most $(1+\eps)s/n$.
    This gives the lower bound on letting $\eps$ decrease to zero.
    For the reverse inequality, join each vertex to its antipode by flipping the coordinates in order.
    The $p$th power of the distance is at most $n^{p-1}$ times the sum of the $p$th powers of the edge lengths on this path.
    Average over the initial vertex, observing that the vertex before each flip is uniform.
\end{remark}

\section{Comparison with the Radon--Nikodým property}\label{sec:scope}

We first record that Theorem~\ref{thm:main} applies to spaces without the RNP.

\begin{proposition}\label{prop:scope}
    There is a dual Banach space of type $2$ without the RNP.
    It has a separable closed subspace $E$ of type $2$ without the RNP, and $E$ is the closed linear span of a norm compact convex set.
\end{proposition}

\begin{proof}
    James constructed a nonreflexive space $J$ of type $2$ \cite{James1978}.
    In particular, $J$ is not superreflexive.
    By a theorem of Ostrovskii \cite[Theorem~1.8]{Ostrovskii2014} there are a separable space $Z$ with nonseparable dual $Z^*$ and a constant $L$ such that every finite dimensional subspace of $Z^*$ embeds linearly into $J$ with distortion at most $L$.
    Given finitely many vectors in $Z^*$, embed their span into $J$ by a map $U$ with $\norm U\le1$ and $\norm{U^{-1}}\le L$ on its range.
    Applying the type inequality in $J$ to their images gives type $2$ in $Z^*$ with constant at most $L$ times that in $J$.
    The dual of a separable space has the RNP if and only if it is separable \cite[p.~2]{Ostrovskii2014}.
    Thus $Z^*$ does not have the RNP.
    Since the RNP is determined by separable subspaces, some separable closed subspace $E$ of $Z^*$ does not have it.
    If $(e_i)$ is dense in the unit ball of $E$, then the closed convex hull of $\{0\}\cup\{e_i/i:i\ge1\}$ is norm compact and spans a dense subspace of $E$.
\end{proof}

Conversely, let $X=(\bigoplus_n\ell_1^n)_{\ell_2}$.
This space is reflexive, so it has the RNP.
The unit vectors of the block $\ell_1^n$ show that $X$ has no type $p>1$.
Thus the RNP and nontrivial type are independent properties of the ambient space.

Even the local exclusion in Corollary~\ref{cor:local} can fail when the retraction exists.
Take the identity action on the closed unit ball of this $X$ and fix $k\ge1$ and $0<s\le2$.
In any block $\ell_1^n$ with $n>k$, put
$$
    y_v=(1-s/2)e_{k+1}+\frac{s}{2k}\sum_{j=1}^k(-1)^{v_j}e_j
    \qquad(v\in\{0,1\}^k).
$$
Then $\norm{y_v}=1$ and $\norm{y_u-y_v}=s\,d_k(u,v)$.
The norm of the restriction of any $h\in X^*$ to the $n$th block tends to zero, since the sequence of these norms is square summable.
Thus every weak neighborhood of zero contains such isometric copies on the unit sphere at all these scales and in every dimension.
Each singleton is invariant, so the ball is far from minimal.

Two questions remain.
We do not know whether left amenability can be replaced by left reversibility in Theorem~\ref{thm:main}.
The existence of the elements $c_j(u)$ in the proof of Lemma~\ref{lem:finite} uses only left reversibility, and the invariant mean is needed for \eqref{eq:flat} and for the choice of independent parameters.
We also do not know whether a space of nontrivial type can fail the tree condition $(*)$ of \cite[Section~2]{BorzRNP2026}, which is weaker than the RNP and also implies the conclusion of Theorem~\ref{thm:main}.

\end{document}